\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\hypersetup{pdftitle={A uniform 7/48 cubic upper bound for reset thresholds},
 pdfauthor={Sungbin Hong},pdfsubject={Synchronizing automata and reset thresholds}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\rt}{\operatorname{rt}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\corank}{\operatorname{corank}}

\newcommand{\RR}{\mathbb R}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\PF}{\operatorname{PF}}
\newcommand{\de}{\mathrm d}
\newcommand{\lean}[1]{{\small\texttt{\detokenize{#1}}}}

\title{A uniform $7/48$ cubic upper bound for reset thresholds}
\author{Sungbin Hong\\[3pt]
  \small Department of Electrical and Electronic Engineering\\
  \small Faculty of Engineering, The University of Tokyo\\
  \small Tokyo, Japan\\
  \small\href{mailto:hongsungbin2@g.ecc.u-tokyo.ac.jp}{\texttt{hongsungbin2@g.ecc.u-tokyo.ac.jp}}}
\date{November 13, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that every complete synchronizing deterministic finite
automaton $A$ with $n$ states satisfies
$\rt(A)\le\frac{7}{48}n^3+o(n^3)$,
uniformly over the automaton and its finite alphabet.
The coefficient is the milestone proposed in Trahtman's 2011 half-rank
approach.
The argument fixes a short word whose kernel is stable over a dyadic
length interval. Degree transport in the graphs of pairs mergeable by
short words, combined with a simultaneous selection of times of small
degree growth, gives a compression bound for every sufficiently large
subset of states. The bound remains available after replacing the current
word. We combine it with the cheap-gap construction and the Pin--Frankl
rank upgrade: the cost of reaching half rank is paid by a saving in the
subsequent rank reductions. The required scalar comparison has an
elementary analytic proof over its entire parameter domain.
An explicit two-parameter estimate proves uniformity and extends the
result from strongly connected automata to arbitrary complete
synchronizing automata. The full theorem, including the word constructions used as classical
inputs, has also been formalized in Lean~4.
\end{abstract}


\section{Introduction}

A reset word of a deterministic finite automaton sends all states to one
state. The least length of such a word is its reset threshold.
The \v{C}ern\'y conjecture predicts the bound $(n-1)^2$ for every
synchronizing automaton with $n$ states. Our result concerns the cubic
upper bound and does not establish the conjectured quadratic bound.

The classical Pin--Frankl estimate is $(n^3-n)/6$ \cite{Frankl,Pin}.
The specific milestone $7/48$ comes from Trahtman's 2011 proposal
\cite{Trahtman2011}, whose contribution and subsequent withdrawal are
discussed below. Szyku\l a developed the avoiding-word approach into a
proved improvement of the general cubic coefficient \cite{Szykula}.
Shitov's subsequent estimate has coefficient
$8257/49923$, approximately $0.1654$ \cite{Shitov}.
For classical background and recent open problems we refer to
\cite{Volkov2008,Survey}. The quadratic benchmark is attained by
\v{C}ern\'y's classical family \cite{Cerny1964}.
An earlier preprint of the present author studies degree transport and
a different improvement of the cubic coefficient \cite{Hong}.
The proof below gives the required transport arguments directly and does
not use the upper-bound theorem of that preprint.

\begin{theorem}\label[theorem]{thm:main}
Every complete synchronizing deterministic finite automaton $A$
with $n$ states over a finite input alphabet satisfies
\[
  \rt(A)\le \frac{7}{48}n^3+o(n^3).
\]
The remainder is uniform over all such automata and input alphabets.
\end{theorem}
Equivalently, for every $\zeta>0$ there is an integer $N(\zeta)$ such
that, for every $n\ge N(\zeta)$ and every such $A$,
$\rt(A)\le(7/48+\zeta)n^3$.
In particular, if $R(n)$ is the maximum reset threshold among all such
$n$-state automata, then $\limsup_{n\to\infty}R(n)/n^3\le7/48$.

The order of quantifiers is part of the assertion: $N(\zeta)$ is
independent of the alphabet and the transition function. All word lengths
in this paper count letters of the original alphabet.

\subsection{Trahtman's proposal and the origin of the milestone}
\label{sec:trahtman}

Trahtman's paper \emph{Modifying the upper bound on the length of minimal
synchronizing word}, published at FCT~2011 \cite{Trahtman2011}, proposed
the finite upper bound
\begin{equation}\label{eq:trahtman-claim}
 \rt(\mathcal A)\le\frac{n(7n^2+6n-16)}{48}
 \qquad\text{(the 2011 claim, subsequently withdrawn).}
\end{equation}
Its structural idea was to reach an image of approximately half the
states at quadratic cost and then apply the classical compression bound
to the remaining image. In the published-version preprint, Lemma~4
claimed a word of length at most $k^2$ and corank at least $k$ up to
the halfway range; Theorem~2 combined this with the completion sum.
This is the starting point for the numerical target of the present work.

The coefficient can be seen directly from the classical rank charges.
At normalized corank $a$, their leading cost is $a^2n^2/2$ per rank.
Therefore the completion after reaching half rank has leading cost
\begin{equation}\label{eq:half-rank-origin}
 n^3\int_{1/2}^{1}\frac{a^2}{2}\,\de a
   =\frac7{48}n^3,
 \qquad
 n^3\int_0^{1/2}\frac{a^2}{2}\,\de a=\frac1{48}n^3.
\end{equation}
A uniform quadratic construction of the first half would remove the
second contribution and leave $7/48$ as the cubic coefficient.
This explains both the significance of the proposed value and why the
cost before half rank is decisive.

The claimed bound was not established by the 2011 proof. Its Lemma~3
asserted short avoidance of any prescribed state. Gonze, Jungers, and
Trahtman \cite{Correction} gave a four-state counterexample in which
avoiding one state requires six letters, contradicting the asserted
bound of $n$ letters. The arXiv record \cite{TrahtmanWithdrawal} states
that the paper was withdrawn because this key lemma was wrong and the
paper's assertion had not been proved. We distinguish that unproved
polynomial claim from the two-phase idea that continued to be useful.

That idea is explicitly credited to Trahtman in Shitov's introduction
\cite{Shitov}; Szyku\l a's avoiding-word method \cite{Szykula} provides
the intervening linear-algebraic ingredient. The singleton-fiber
mechanism also links these constructions: omitting a singleton input of
a current word can lower its rank after a suitable splice. In the
stable-rank upgrade used here, avoidance is obtained under an explicit
rank-stability condition, through the valid avoid-or-compress lemma.
No assertion of uniformly short avoidance of a prescribed state is
used. Theorem~\ref{thm:main} establishes the uniform asymptotic
$7/48$ coefficient; it does not assert the withdrawn finite polynomial
\eqref{eq:trahtman-claim} or the old quadratic half-rank lemma.

\subsection{Contribution and proof strategy}

The constant $7/48$ is the leading cost of the usual Pin--Frankl
completion after reaching half rank. The obstacle is the cost of reaching
that rank. We pay this cost by making the completion cheaper, rather than
requiring the entire first half to have subcubic cost. A short plateau
word of corank $C$ supplies a uniform first-compression cost near $C^2$,
valid down to approximately half the number of its kernel blocks.
Consequently it continues to save rank-reduction cost after the current
word has already reached half rank.

For normalized parameters $c=C/n$ and $x=\rho/n$, where $\rho$ marks
the first long gap in minimum corank lengths, the leading prefix cost is
at most
\begin{equation}\label{eq:intro-prefix}
 p(c,x)=\min\{c^2(1/2-x),\;2(x-c)_+W(x)\},\qquad
 W(x)=\begin{cases}1/16,&x\le1/4,\\x(1/2-x),&x\ge1/4.\end{cases}
\end{equation}
Here $y_+=\max\{y,0\}$. The saving in the completion is
\begin{equation}\label{eq:intro-saving}
 S(c)=\int_{1/2}^{(1+c)/2}(a^2/2-c^2)_+\,\de a.
\end{equation}
The central scalar fact is $p(c,x)\le S(c)$ for
$0\le c,x\le1/2$. Its proof in \cref{sec:scalar} uses polynomial
identities and interval restriction; it requires no sampling or numerical
optimization.

The present argument uses short paths between two states, pays the rank
loss of those paths, and applies avoid-or-compress with its explicit
set and stability hypotheses. In particular, the positive leading prefix
cost $p(c,x)$ is paid by the completion saving $S(c)$; it is not necessary
to establish the quadratic half-rank claim discussed in
\cref{sec:trahtman}.

\section{Words, compression, and classical upgrades}\label{sec:words}

Let $\mathcal A=(Q,\Sigma,\delta)$ be a complete deterministic finite
automaton, with $|Q|=n\ge1$. Write $q\cdot w$ for the right action of
a word $w\in\Sigma^*$, and $T\cdot w=\{q\cdot w:q\in T\}$ for a
subset $T\subseteq Q$. Thus $q\cdot(uv)=(q\cdot u)\cdot v$.
The rank of $w$ is $\rk(w)=|Q\cdot w|$, and its corank is
$n-\rk(w)$. Synchronization means that some word has rank one.
A word compresses $T$ if $|T\cdot w|<|T|$.
For fixed $n$, there are only $n^n$ distinct transition maps of a letter.
Removing duplicate letters preserves shortest word lengths, so the
maximum $R(n)$ over arbitrary finite alphabets is well defined.

For integers $t\ge0$, let $E_t$ be the simple graph on $Q$ in which
distinct $p,q$ are adjacent if some word of length at most $t$ merges
them. The graphs $E_t$ increase with $t$. Write
$e_t=|E(E_t)|$, $\delta_t=\min_q\deg_{E_t}(q)$, and
$\Delta_t=\max_q\deg_{E_t}(q)$. A subset is independent in $E_t$
exactly when no word of length at most $t$ compresses it.

We use the following standard constructions. They are also proved in the
accompanying formalization, as described in \cref{sec:formal}.

\begin{lemma}[Pin--Frankl compression]\label[lemma]{lem:pf}
If $\mathcal A$ is synchronizing and $T\subseteq Q$ has cardinality
$s\ge2$, some word of length at most $\binom{n-s+2}{2}$ compresses $T$.
In particular, a word of corank $r\le n-2$ can be extended to a word
of larger corank at extra cost at most
\[
 \PF(r)=\binom{r+2}{2}.
\]
Starting from a word of corank at least $C$, the remaining reset cost
is at most
\begin{equation}\label{eq:pf-sum}
 \sum_{r=C}^{n-2}\PF(r)
 =\binom{n+1}{3}-\binom{C+2}{3}
 \le\frac{n^3-C^3}{6}.
\end{equation}
\end{lemma}

The subset bound is the classical consequence of Frankl's set-pair
theorem and Pin's shortest-word argument \cite{Frankl,Pin}.
The last identity telescopes. If a rank reduction skips coranks, omitting
their nonnegative charges can only decrease the total cost.

\begin{lemma}[Avoid-or-compress and stable-rank upgrade]\label[lemma]{lem:stable}
Suppose $\varnothing\ne P\subsetneq T\subseteq Q$ and some word $z$
satisfies $P\nsubseteq T\cdot z$. Then there is such an avoidance, or
a compression of $T$, within $n-|P|$ letters.
Consequently, if $u$ has corank $r\ge1$, $2(r+1)\le n$, and a word
$v$ satisfies
\begin{equation}\label{eq:stability}
 \rk(v)\le\rk(w)\quad\text{whenever }|w|\le|v|+2r,
\end{equation}
there is a word of corank at least $r+1$ and length at most
$|u|+|v|+2r$.
\end{lemma}

The first assertion is Szyku\l a's avoiding-word lemma; the second is
the stable-rank construction in Shitov's argument, within the
Trahtman--Szyku\l a half-rank approach discussed in \cref{sec:trahtman},
\cite[Lemma~2]{Szykula}, \cite[Theorem~2]{Shitov}.
We recall the second deduction to specify the actual word involved.
Let $P$ be the inputs lying in singleton fibers of $u$. At most $2r$
inputs lie in nonsingleton fibers, so $|P|\ge n-2r\ge2$.
Put $T=Q\cdot v$. If $P\nsubseteq T$, use the empty suffix.
If $P\subsetneq T$, synchronization permits eventual avoidance of some
element of $P$; avoid-or-compress and \eqref{eq:stability} give a word
$z$, $|z|\le n-|P|\le2r$, with $P\nsubseteq Q\cdot vz$.
The compression alternative contradicts \eqref{eq:stability}.
If $P=T$, some letter must change $P$ as a set, since otherwise every
word preserves a set of at least two states. Such a letter already omits
an element of $P$. In every case the actual word $vzu$ misses the unique
output associated with an omitted singleton input of $u$, and its image
is contained in $Q\cdot u$. Its rank therefore decreases as required.

\begin{lemma}[Accounting for replacement words]\label[lemma]{lem:descent}
Suppose that for each actual word of corank $r<T$ under consideration,
an actual word of larger corank and length at most $|u|+b_r$ exists,
where $b_r\ge0$. From a word of corank at least $C$ one can reach
corank at least $T$ at additional cost at most $\sum_{r=C}^{T-1}b_r$.
The new words need not extend the previous words.
\end{lemma}
\begin{proof}
Induct on $\max\{T-\corank(u),0\}$. Apply the stated upgrade if the
target has not been reached. After a jump in corank, the remaining sum
is at most the old tail with its first term removed, since all skipped
terms are nonnegative. This gives the claimed bound.
\end{proof}

\section{A fixed kernel and degree transport}\label{sec:transport}

In this and the next two sections the automaton is strongly connected
and synchronizing. Put $h=n-1$. Every ordered pair of states has a
connecting word of length at most $h$: a shortest directed path has no
repeated vertex. Define
\[
 D(t)=\max_{|w|\le t}(n-\rk(w)).
\]
The maximum is attained, $D$ is nondecreasing, and $0\le D(t)\le n-1$.

\begin{lemma}[Dyadic plateau]\label[lemma]{lem:plateau}
For every integer $J\ge1$, there are $j<J$ and a word $v$ such that,
with $\ell=(2^{j+1}-1)h$, $C=D(\ell)$, and $m=n-C$,
\begin{gather}
 |v|\le\ell<2^J n,\qquad \rk(v)=m,\qquad D(h)\le C,\label{eq:plateau-short}\\
 a_0:=D(2\ell+h)-C\le\left\lfloor\frac{n-1}{J}\right\rfloor.
 \label{eq:plateau-increment}
\end{gather}
In particular, every word of length at most $2\ell+h$ has rank at
least $m-a_0$.
\end{lemma}
\begin{proof}
Write $\ell_i=(2^{i+1}-1)h$. Then $2\ell_i+h=\ell_{i+1}$, and
the $J$ increments $D(\ell_{i+1})-D(\ell_i)$ telescope to at most
$n-1$. One increment is at most $\lfloor(n-1)/J\rfloor$.
Choose an attaining word at its left endpoint. The other assertions
follow from monotonicity and $j+1\le J$.
\end{proof}

Fix this word $v$ for all subsequent queries. Its kernel partitions $Q$
into $m$ nonempty blocks, labeled by the states of $Q\cdot v$.
For a state $q$ define
\[
 K_t(q)=\#\{\text{kernel blocks wholly contained in }N_{E_t}(q)\},
 \qquad K_t=\max_{q\in Q}K_t(q).
\]
Let $\Gamma_t$ be the graph on the $m$ blocks in which two distinct
blocks are joined if all cross pairs are edges of $E_t$.
All these definitions use the same kernel. Hence $K_t$, the graphs
$\Gamma_t$, and their minimum and maximum degrees are nondecreasing
with time.

\begin{lemma}[Exact transport]\label[lemma]{lem:transport}
For every $t\ge0$, putting $d=D(h)$ and $B=\ell+h$, we have
\begin{align}
 \max\deg(\Gamma_t)&\le K_t,\label{eq:quotient-upper}\\
 K_t&\le\deg_{\Gamma_{t+B}}(A)+a_0
       &&\text{for every kernel block }A,\label{eq:whole-transport}\\
 \deg_{E_t}(q)&\le d+\deg_{E_{t+h}}(p)
       &&\text{for every }p,q\in Q.\label{eq:ordinary-transport}
\end{align}
\end{lemma}
\begin{proof}
Every quotient neighbor of a block is wholly adjacent to any chosen
state of that block. This proves \eqref{eq:quotient-upper}.

For \eqref{eq:whole-transport}, choose $x$ with $K_t(x)=K_t$ and a
word $w$ of length at most $h$ sending the label $A\cdot v$ to $x$.
The word $vw$ sends the whole block $A$ to $x$ and is constant on
each original kernel block. Its image meets at least $m-a_0$ original
blocks: the number of such blocks is exactly $\rk(vwv)$, to which
\cref{lem:plateau} applies. Thus at most $a_0$ blocks are missed.
For each wholly adjacent block at time $t$ that is met by this image,
choose a source block mapped into it by $vw$. Distinct met blocks
have distinct source blocks. Such a source block is different from $A$,
since the image of $A$ is $x$ and an open neighborhood excludes $x$.
For each pair of states in $A$ and this source block, concatenate $vw$
with a merging witness of length at most $t$. This proves their complete
join by time $t+B$. At least $K_t-a_0$ source blocks have been counted.

For \eqref{eq:ordinary-transport}, take a connector $u$, $|u|\le h$,
from $p$ to $q$. Its image omits at most $d$ states. Every state in
$N_{E_t}(q)\cap Q\cdot u$ has a preimage different from $p$. These
preimages are neighbors of $p$ in $E_{t+h}$: append the actual
merging witness after $u$. Distinct image states give distinct
preimages. At most $d$ earlier neighbors are absent from the image,
which proves the inequality.
\end{proof}

\section{A simultaneous time of small growth}\label{sec:calm}

The following selection keeps the kernel fixed and works uniformly for
every queried horizon. This matters when the horizon is the shortest
compression length of a subsequently chosen subset.

\begin{lemma}\label[lemma]{lem:calm}
Let $M\ge1$, $B=\ell+h$, and $L=B+3h$. If $T\ge B+ML$, there
is an integer $q$ such that
\begin{gather}
 B\le q\le T,\qquad T-q\le ML,\label{eq:calm-time}\\
 K_q\le\deg_{\Gamma_q}(A)+a_0+\tau
       \quad\text{for every block }A,\label{eq:calm-quotient}\\
 \Delta_q\le\delta_q+d+\tau,
       \qquad\tau=\left\lfloor\frac{3n}{M}\right\rfloor.
 \label{eq:calm-spread}
\end{gather}
\end{lemma}
\begin{proof}
Put $a=T-(B+ML)$ and $t_i=a+B+iL$ for $0\le i<M$.
At these times consider the nonnegative loads
\[
 (K_{t_i}-K_{t_i-B})
 +(\delta_{t_i+h}-\delta_{t_i})
 +(\Delta_{t_i}-\Delta_{t_i-2h}).
\]
For each of the three monotone sequences, the corresponding intervals
have disjoint interiors, so their increments sum to at most $n$.
All indices are nonnegative, since $B\ge2h$. The total load over all
$i$ is at most $3n$. Thus one load is at most $\lfloor3n/M\rfloor$.
Take its time as $q$. It satisfies \eqref{eq:calm-time}.
Apply \eqref{eq:whole-transport} at $q-B$ and use the small increment
of $K$ to obtain \eqref{eq:calm-quotient}.
Finally \eqref{eq:ordinary-transport} gives
$\Delta_q\le d+\delta_{q+h}$; the selected minimum-degree increment
proves \eqref{eq:calm-spread}.
\end{proof}

The third increment is included in the formal selection lemma, which
also controls $\Delta_q-\Delta_{q-2h}$. Only the first two consequences
are needed in the cost argument below.

\section{Compression of every large subset}\label{sec:cap}

Let $s$ be the number of inputs belonging to singleton kernel blocks.
If the nonsingleton blocks have sizes $b_i\ge2$, then
$\sum_i(b_i-1)=C$ and $\sum_i b_i\le2C$. Consequently
\begin{equation}\label{eq:singleton-count}
 s\ge n-2C.
\end{equation}

\begin{lemma}[Independent-set capacity]\label[lemma]{lem:capacity}
Suppose $q\ge|v|$, and an independent set $T$ in $E_q$ has size $b$.
If all degrees in $\Gamma_q$ lie between $K_q-\eta_0$ and $K_q$,
then
\begin{equation}\label{eq:capacity}
 (2b-m)K_q\le b\eta_0.
\end{equation}
\end{lemma}
\begin{proof}
Each kernel block is a clique in $E_q$, since $v$ merges its states.
Thus $T$ occupies $b$ distinct blocks. They are independent in
$\Gamma_q$, by the definition of complete joins. The number of edges
from those blocks to their complement is at least $b(K_q-\eta_0)$
and at most $(m-b)K_q$. Rearrangement proves \eqref{eq:capacity}.
\end{proof}

\begin{lemma}[Pair geodesic]\label[lemma]{lem:geodesic}
If $T$ has at least two states and its shortest compression length is
$l$, then $e_q\ge q$ for every integer $0\le q\le l$.
\end{lemma}
\begin{proof}
The value $l$ is the minimum merging distance of a pair in $T$.
Choose such a pair and a shortest merging word of length $l$.
The pairs obtained after its first $i$ letters, for $0\le i<l$,
have merging distances exactly $l-i$. A shorter continuation would
contradict shortestness of the original word. They are distinct, and
the $q$ pairs with distances $1,\ldots,q$ are edges of $E_q$.
\end{proof}

\begin{proposition}[Uniform subset compression]\label[proposition]{prop:cap-finite}
Use the fixed plateau word of \cref{lem:plateau}, choose $M\ge1$,
and put
\[
 \eta_0=a_0+\left\lfloor\frac{3n}{M}\right\rfloor,
 \quad \tau=\left\lfloor\frac{3n}{M}\right\rfloor,
 \quad \Omega=1+B+M(B+3h).
\]
For any $\epsilon,\delta>0$ satisfying
$C\le(1/2-\delta)n$, every subset $T\subseteq Q$ with
\[
 |T|\ge2,\qquad |T|\ge m/2+\epsilon n
\]
can be compressed by an original-alphabet word of length at most
\begin{equation}\label{eq:finite-cap}
 C^2+\frac{\eta_0 n}{8\epsilon\delta}
     +\frac{\tau n}{2}
     +\frac{\eta_0 n}{4\epsilon}+\Omega.
\end{equation}
The word $v$ is chosen before $T$ and is common to all these subsets.
\end{proposition}
\begin{proof}
Let $l$ be the shortest compression length of $T$, which exists by
synchronization. If $l\le\Omega$, \eqref{eq:finite-cap} is immediate.
Otherwise apply \cref{lem:calm} to $T_0=l-1$. We obtain $q<l$,
$q\ge B\ge|v|$, and $l\le q+\Omega$.
The set $T$ is independent in $E_q$. By \cref{lem:capacity}, writing
$b=|T|$ and using $b\le n$,
\[
 2\epsilon nK_q\le (2b-m)K_q\le b\eta_0\le n\eta_0,
 \qquad K_q\le\frac{\eta_0}{2\epsilon}.
\]
If $b>m$, independence already contradicts the kernel clique property;
thus the same reasoning covers every possible long-time case.

The sum of the ordinary $E_q$ degrees of all singleton inputs is at
most $nK_q$. Indeed, count incidences from each original vertex: its
singleton neighbors are whole kernel blocks and number at most $K_q$.
Since \eqref{eq:singleton-count} gives $s\ge2\delta n>0$, some
singleton input has degree at most $nK_q/s$. By
\eqref{eq:calm-spread},
\[
 \Delta_q\le d+\tau+\frac{nK_q}{s}.
\]
At most $2C$ original states are nonsingletons. Summing their degrees
by this maximum and singleton degrees by the incidence bound yields
\begin{align*}
 e_q&\le\frac{nK_q}{2}+C(d+\tau)+\frac{CnK_q}{s}\\
 &\le C^2+\frac{\eta_0n}{4\epsilon}
          +\frac{\tau n}{2}
          +\frac{\eta_0n}{8\epsilon\delta}.
\end{align*}
Here $d\le C\le n/2$ and $s\ge2\delta n$ were used.
Finally \cref{lem:geodesic} gives $q\le e_q$, and $l\le q+\Omega$
proves the result.
\end{proof}

\subsection{Fixing the auxiliary parameter first}
For an integer $k\ge1$, define
\begin{align}
 J&=k^2,& M&=k,&
 \eta_k&=k^{-2}+3k^{-1},\nonumber\\
 \delta_k&=\eta_k^{1/8},&
 \epsilon_k&=\eta_k^{1/4},&
 \theta_k&=\frac{\eta_k^{5/8}}8+\frac3{2k}
                         +\frac{\eta_k^{3/4}}4,\label{eq:parameters}\\
 A_k&=2^{k^2},&
 H_k&=(k+1)2^{k^2}+3k+1.\nonumber
\end{align}
For this fixed $k$, \cref{lem:plateau} supplies $|v|\le A_kn$.
Moreover $\eta_0\le\eta_kn$, $\tau\le3n/k$, and
$\Omega\le H_kn$. The last inequality follows by bounding
$B\le A_kn$, $h\le n$, and $1\le n$.
Substitution in \eqref{eq:finite-cap} gives the following form.

\begin{corollary}\label[corollary]{cor:normalized-cap}
For each $k\ge1$, every strongly connected synchronizing $n$-state
automaton has an actual word $v$, $|v|\le A_kn$, such that, if its
corank $C$ satisfies $C\le(1/2-\delta_k)n$, then every subset of at
least two states and of size at least
$(n-C)/2+\epsilon_kn$ can be compressed at cost at most
\begin{equation}\label{eq:normalized-cap}
 C^2+\theta_kn^2+H_kn.
\end{equation}
\end{corollary}

The error $\theta_k$ tends to zero as $k\to\infty$, whereas $H_k$
is fixed when $n\to\infty$. No parameter in this corollary depends on
the alphabet or on the queried subset.

\section{Reaching half rank with cheap gaps}\label{sec:prefix}

Put $H=\lfloor n/2\rfloor$. For $0\le i\le n-1$, let $\lambda_i$
be the minimum length of a word of corank at least $i$.
Set $\lambda_0=0$ and $g_i=\lambda_{i+1}-\lambda_i$ where defined.
Choose the least $\rho<H$ with $g_\rho>n$ if it exists, and otherwise
put $\rho=H$. Then
\begin{equation}\label{eq:rho-short}
 \lambda_\rho\le n\rho\le n^2.
\end{equation}
For $n\ge4$, $\rho\ge1$: a synchronizing automaton with more than
one state has a singular letter, so $\lambda_1=1$.

If $\rho=H$, \eqref{eq:rho-short} and \cref{lem:pf} already give
a reset word of length at most $(7/48)n^3+2n^2$.
In the rest of this section assume $1\le\rho<H$ and $g_\rho>n$.

\begin{lemma}[Gap upgrade]\label[lemma]{lem:gap-upgrade}
For $\rho\le r<H$, a word of corank $r$ admits an upgrade of extra
cost at most
\begin{equation}\label{eq:gap-cost}
 2r+\sum_{\substack{0\le j<\rho\\i_j\le r}}2i_j,
 \qquad i_j=\lceil g_j/2\rceil.
\end{equation}
\end{lemma}
\begin{proof}
Choose the first index $\tau\le\rho$ whose gap exceeds $2r$.
It exists because $g_\rho>n>2r$. A shortest word of length
$\lambda_\tau$ has corank exactly $\tau$ and is rank-minimal among
words of length at most $\lambda_\tau+2r$.
Apply \cref{lem:stable}. All earlier gaps are at most $2r$, so
\[
 \lambda_\tau=\sum_{j<\tau}g_j
 \le\sum_{\substack{j<\rho\\i_j\le r}}2i_j.
\]
This is also the gap construction underlying
\cite[Theorem~5]{Shitov}.
\end{proof}

\begin{proposition}[Cheap-gap prefix]\label[proposition]{prop:gap-prefix}
If an actual word $v$ has corank $C$ and length at most $\ell$, there
is an actual word of corank at least $H$ and length at most
\begin{equation}\label{eq:gap-prefix}
 2(\rho-C)_+n^2W(\rho/n)+n\ell+3n^2.
\end{equation}
Here $(\rho-C)_+=\max\{\rho-C,0\}$, with $C$ and $\rho$ integers.
\end{proposition}
\begin{proof}
Start with a word of length $\lambda_\rho$ and corank at least
$\rho$, and use \cref{lem:gap-upgrade,lem:descent}.
In the full nominal sum over $r=\rho,\ldots,H-1$, the weight $2i$
of a gap in bucket $i$ occurs exactly
\begin{equation}\label{eq:gap-participation}
 (H-\max\{\rho,i\})_+
\end{equation}
times. The actual construction may skip ranks, reducing this sum.
Let $C_0=\min\{C,\rho\}$. The first $C_0$ gaps have total
$\lambda_{C_0}\le\lambda_C\le\ell$, and their rounded weights sum
to at most $\ell+C_0$, because $2\lceil g/2\rceil\le g+1$.
Their total exposure is at most $n(\ell+C_0)\le n\ell+n^2$.

For each of the at most $\rho-C_0$ remaining gaps, put $y=i/n$ and
$x=\rho/n$. Its exposure is at most
\[
 2n^2y\pos{1/2-\max\{x,y\}}\le2n^2W(x).
\]
For $y\le x$ this follows from $y(1/2-x)\le x(1/2-x)$.
For $y\ge x$, the parabola $y(1/2-y)$ is maximized at $1/4$ if
$x\le1/4$, and at $x$ otherwise. Values $y\ge1/2$ contribute zero.
Finally $\sum_{r=\rho}^{H-1}2r\le n^2$, and the initial word costs
at most $n^2$. Adding these bounds proves \eqref{eq:gap-prefix}.
The same argument handles $C\ge\rho$ through $C_0=\rho$.
\end{proof}

\begin{proposition}[Combined actual prefix]\label[proposition]{prop:combined-prefix}
Suppose the same word $v$ has corank $C$, length at most $\ell$,
and supplies a compression cap $C^2+U$, $U\ge0$, for every subset
of size at least two and at least $(n-C)/2+\epsilon n$.
Put $c=C/n$, $x=\rho/n$, and $E=\lceil\epsilon n\rceil$.
Then an actual word $u$ of corank at least $H$ exists with
\begin{equation}\label{eq:combined-prefix}
 |u|\le p(c,x)n^3+\frac{nU}{2}+\frac{En^2}{2}
                      +n\ell+3n^2.
\end{equation}
\end{proposition}
\begin{proof}
There are two constructions. The gap construction is
\eqref{eq:gap-prefix}, whose leading term is
$2(x-c)_+W(x)n^3$.
For the direct construction, start at corank $\rho$ and use the cap
whenever
\[
 r+E\le R,\qquad R=\left\lfloor\frac{n+C}{2}\right\rfloor.
\]
This guarantees $n-r\ge(n-C)/2+\epsilon n$.
At the remaining ranks below $H$, use the PF upgrade.
Since $R\ge H$, at most $E$ such ranks occur. Each PF charge is at
most $n^2/2$. Overpaying every nominal rank by $C^2+U$, and then
adding the exceptional charges, bounds the direct word length by
\[
 n^2+(H-\rho)(C^2+U)+En^2/2
 \le c^2(1/2-x)n^3+nU/2+En^2/2+n^2.
\]
Select the cheaper of these two actual words. Enlarging the errors
to the common nonnegative remainder in \eqref{eq:combined-prefix}
proves the proposition. The images of the two candidate words have
not been identified with one another.
\end{proof}

\section{Paying the prefix from the completion saving}\label{sec:scalar}

We first establish the scalar comparison from
\cref{eq:intro-prefix,eq:intro-saving} independently of the automaton.

\begin{lemma}[Scalar payment]\label[lemma]{lem:payment}
For $0\le c,x\le1/2$, one has $p(c,x)\le S(c)$.
\end{lemma}
\begin{proof}
If $x\le c$, then $p(c,x)=0$ and the assertion follows from
nonnegativity of the integral. Suppose $x>c$ and put $d=1/2-c$.

First let $0\le c\le1/3$. Since $W(x)\le1/16$, a convex combination
of the two bounds defining $p$ gives
\begin{equation}\label{eq:envelope}
 p(c,x)\le\min\{c^2(1/2-x),(x-c)/8\}
       \le\frac{c^2d}{1+8c^2}.
\end{equation}
Use weights $1/(1+8c^2)$ and $8c^2/(1+8c^2)$ in the last step.
On the integration interval $a^2/2\ge1/8\ge c^2$, so
\[
 S(c)=\frac{c(3+3c-23c^2)}{48}.
\]
Subtracting the last expression in \eqref{eq:envelope} yields
\[
 S(c)-\frac{c^2d}{1+8c^2}
  =\frac{cF(c)}{48(1+8c^2)},\qquad
 F(c)=3-21c+49c^2+24c^3-184c^4.
\]
For $t=3c\in[0,1]$, the exact identity
\begin{align*}
 F(t/3)={}&3(1-t)^4+5t(1-t)^3
       +\frac{22}{9}t^2(1-t)^2\\
       &+\frac{25}{9}t^3(1-t)+\frac5{81}t^4
\end{align*}
shows that $F(c)\ge0$.

Now let $1/3\le c\le1/2$. Since $x>c>1/4$ and $2x\le1$,
\[
 p(c,x)\le2x(x-c)(1/2-x)
 \le(x-c)(1/2-x)\le d^2/4.
\]
Restrict the integral defining $S(c)$ to
$[3c/2,(1+c)/2]$, an interval of length $d$ contained in its
original interval. On writing $a=3c/2+t$ we obtain
\[
 S(c)\ge\int_0^d\left(\frac{c^2}{8}+\frac{3c}{2}t
                         +\frac{t^2}{2}\right)\de t
       =\frac{c^2d}{8}+\frac{3cd^2}{4}+\frac{d^3}{6}
       \ge d^2/4.
\]
The last inequality uses $3c\ge1$. These arguments include $c=0$
and $c=1/2$, where no strictly positive common margin is needed.
\end{proof}

The formal scalar proof establishes the stronger inequality
$p(c,x)+c/2000\le S(c)$. We use only its weaker consequence above;
the shorter two-case proof is included to make the payment transparent.

\begin{proposition}[Mixed completion]\label[proposition]{prop:suffix}
Under the cap assumptions of \cref{prop:combined-prefix}, assume
$0\le c=C/n\le1/2$. From any actual word $u$ of corank at least
$H$ one can reach rank one with a word $w$ satisfying
\begin{equation}\label{eq:suffix}
 |w|\le |u|+\left(\frac7{48}-S(c)\right)n^3
                     +nU+\frac{En^2}{2}+3n^2.
\end{equation}
\end{proposition}
\begin{proof}
At nominal corank $r\le n-2$, use the cap or the PF upgrade, whichever
is cheaper, when $r+E\le R=\lfloor(n+C)/2\rfloor$; otherwise use
PF. All options produce actual words. The cap applies to the actual
image of each current word, including a word obtained by replacement.

The PF charge obeys
\[
 \PF(r)\le r^2/2+2n,\qquad \PF(r)\le n^2/2.
\]
For bulk ranks, the selected cost is at most
$\min\{r^2/2,C^2\}+U+2n$.
Of the ranks with $r\le R$, at most $E$ fail the bulk condition;
charge an extra $n^2/2$ for each. This count follows by injecting such
an $r$ into $\{0,\ldots,E-1\}$ via $r\mapsto R-r$.

Set $A=(1+c)/2$ and define the nondecreasing function
\[
 f_c(a)=\begin{cases}\min\{a^2/2,c^2\},&a\le A,\\
                         a^2/2,&a>A.\end{cases}
\]
It can have an upward jump at $A$. Its left Riemann sum is still
bounded above by its integral. Since $H/n\ge1/2-1/(2n)$ and
$f_c\le1/2$ on $[0,1]$,
\[
 n^2\sum_{r=H}^{n-2}f_c(r/n)
 \le n^3\int_{1/2}^1 f_c(a)\,\de a+n^2/4.
\]
The integral equals $7/48-S(c)$.
The summed $U$ terms cost at most $nU$, the PF rounding costs at
most $2n^2$, and the exceptional ranks cost at most $En^2/2$.
The remaining Riemann endpoint allowance fits in $3n^2$ together
with PF rounding. Apply \cref{lem:descent} to obtain
\eqref{eq:suffix}.
\end{proof}

\begin{corollary}[Interior finite estimate]\label[corollary]{cor:interior}
Under the same assumptions, $\mathcal A$ has a reset word of length
at most
\begin{equation}\label{eq:interior}
 \frac7{48}n^3+\frac32nU+En^2+n\ell+6n^2.
\end{equation}
\end{corollary}
\begin{proof}
Use \cref{prop:combined-prefix} and then \cref{prop:suffix} from its
selected actual word. The leading remainder is
$(p(c,x)-S(c))n^3\le0$ by \cref{lem:payment}.
\end{proof}

\section{Uniform finite bounds and the general case}\label{sec:uniform}

With the parameters in \eqref{eq:parameters}, define
\begin{equation}\label{eq:EkBk}
 \mathcal E_k=\frac{\delta_k}{8}+2\theta_k+2\epsilon_k,
 \qquad B_k=4(k+1)2^{k^2}+20k+100.
\end{equation}
Then $\mathcal E_k\to0$ as $k\to\infty$, since
$\eta_k\to0$ and all powers in \eqref{eq:parameters} are positive.
The constants are chosen for bookkeeping and are not optimized.

\begin{theorem}[Finite strongly connected bound]\label[theorem]{thm:finite-sc}
Let $k\ge1$ satisfy $\delta_k<1/2$. Every strongly connected
complete synchronizing automaton with $n\ge4$ states has a reset
word of length at most
\begin{equation}\label{eq:finite-sc}
 \left(\frac7{48}+\mathcal E_k\right)n^3+B_kn^2.
\end{equation}
\end{theorem}
\begin{proof}
Choose $v$ from \cref{cor:normalized-cap} and let $C$ be its corank.
If $C\ge(1/2-\delta_k)n$, use $v$ and complete by PF. Since
$0<\delta_k<1/2$,
\[
 \frac{n^3-C^3}{6}
 \le\left(\frac7{48}+\frac{\delta_k}{8}\right)n^3.
\]
For example, integrate the derivative $a^2/2\le1/8$ over
$[1/2-\delta_k,1/2]$; larger $C$ only improves the bound.
The initial word costs at most $A_kn\le B_kn^2$, so
\eqref{eq:finite-sc} follows in this case.

Otherwise $C\le(1/2-\delta_k)n$ and the uniform cap applies.
If $\rho=H$, the shortcut following \eqref{eq:rho-short} suffices.
If $\rho<H$, use \cref{cor:interior} with
\[
 U=\theta_kn^2+H_kn,\qquad \ell=|v|\le A_kn,
 \qquad E=\lceil\epsilon_kn\rceil\le\epsilon_kn+1.
\]
The resulting length is at most
\[
 \left(\frac7{48}+\frac32\theta_k+\epsilon_k\right)n^3
       +\left(\frac32H_k+A_k+7\right)n^2.
\]
Finally
\[
 \tfrac32\theta_k+\epsilon_k\le\mathcal E_k,
 \qquad \tfrac32H_k+A_k+7\le B_k,
\]
which proves the theorem. The shortcut error $2n^2$ also fits inside
this quadratic allowance.
\end{proof}

\begin{lemma}[Entry into a closed core]\label[lemma]{lem:core}
A complete synchronizing automaton has a unique closed strongly
connected component $K$. If $|K|=s$, an actual word of length at most
$(n-s)^2$ sends all states into $K$. The restricted automaton on $K$
is complete and synchronizing over the same alphabet.
\end{lemma}
\begin{proof}
The finite condensation graph has a closed component. Two different
closed components cannot synchronize, so it is unique, and every state
can reach it. A shortest path from a state outside $K$ into $K$ has
length at most $n-s$. Apply its word to a chosen outside state in
the current image. States already in $K$ stay there; the number of
outside image states decreases by at least one. Repeating at most
$n-s$ times gives the entry word at the stated cost.
Restriction preserves completeness and synchronization, since the set
is closed and nonempty.
\end{proof}

\begin{theorem}[Finite bound for all inputs]\label[theorem]{thm:finite-all}
For the same $k$, every complete synchronizing $n$-state automaton
with $n\ge6$ satisfies
\begin{equation}\label{eq:finite-all}
 \rt(\mathcal A)\le
 \left(\frac7{48}+\mathcal E_k\right)n^3+(B_k+2)n^2.
\end{equation}
\end{theorem}
\begin{proof}
First enter the component $K$ of \cref{lem:core}, at cost at most
$n^2$. If $s=|K|\ge4$, apply \cref{thm:finite-sc} inside $K$ and
append its reset word. Since $s\le n$ and all coefficients are
nonnegative, this gives \eqref{eq:finite-all}.
If $s\le3$, the PF bound, or the coarse bound $s^3$, resets the
restriction in at most $27\le n^2$ letters. Together with entry this
costs at most $2n^2$, which is also within \eqref{eq:finite-all}.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Given $\zeta>0$, first choose $k\ge1$ such that
$\delta_k<1/2$ and $\mathcal E_k<\zeta/2$.
Then choose an integer
\[
 N\ge6,\qquad N>\frac{2(B_k+2)}{\zeta}.
\]
For all $n\ge N$, \cref{thm:finite-all} implies the required estimate.
Both choices depend only on $\zeta$. In particular they precede the
alphabet and transition function, which proves uniformity.
\end{proof}

For an explicit common remainder, one can set
\[
 e(n)=\inf_{\substack{k\ge1\\\delta_k<1/2}}
             \left(\mathcal E_k+\frac{B_k+2}{n}\right).
\]
The indexing set is nonempty, $e(n)\ge0$, and $e(n)\to0$ by the
same two-stage choice. For $n\ge6$, \eqref{eq:finite-all} for every
admissible $k$ gives $\rt(\mathcal A)\le(7/48+e(n))n^3$.
Thus $e(n)n^3$ is one common $o(n^3)$ remainder.

\section{Formal verification}\label{sec:formal}

The accompanying Lean~4 development establishes \cref{thm:main}
under the declaration
\begin{center}
\lean{CernyComplete.uniform_seven_forty_eight}.
\end{center}
The threshold $N$ is chosen before the state count, alphabet size,
and transition function. Transitions are total functions, synchronization
means that an actual word sends the whole state set to one point, and
word length is \lean{List.length} over the original alphabet.
Thus the formal statement has the same uniform scope and cost convention
as the theorem in this paper. The PF and stable-rank constructions are
proved within the development; their intermediate interface propositions
are discharged before the final theorem. Its recorded axiom dependencies
are the standard \lean{propext}, \lean{Classical.choice}, and
\lean{Quot.sound}, with no additional axiom or unfinished proof.

The accompanying artifact records clean compilation of 32 mathematical
modules and one audit module, module-by-module kernel replay, and a
successful fresh replay of the final import closure, using Lean~4.35.0
and pinned dependencies. Finite diagnostics supplement these checks;
the scalar inequality and final theorem are proved over their full
domains. Source correspondence and reproduction instructions are given
in Appendices~\ref{app:formal-correspondence} and~\ref{app:formal-reproduction}.
The complete formalization, certificate, execution history, and file hashes
are preserved in a separate artifact. That artifact is not included in
this Hexagon deposit; the deposited source contains the paper and its
AI-use disclosure.

\section*{Acknowledgments and use of AI tools}

OpenAI Codex and Anthropic Claude were used extensively in exploratory
reasoning, proof development, programming, formalization, auditing,
and manuscript preparation. The artifact distinguishes separate
AI review contexts, finite computations, and actual Lean executions.
Those review contexts are not external human peer review.
At the time of this deposit, the human contributor claims no personal
checking or understanding of any part of the proof.
We acknowledge the authors of the classical results and the upstream
formalization contributors identified in Appendix~\ref{app:formal-correspondence}.
No AI system is listed as
an author, and no claim of an external academic review or a priority
adjudication is made by the verification certificate.

\appendix
\section{Formal statement and source correspondence}
\label{app:formal-correspondence}

The proposition of \lean{CernyComplete.uniform_seven_forty_eight}
can be written schematically as follows:
\begin{quote}\small
\begin{verbatim}
forall epsilon : Real, 0 < epsilon -> exists N : Nat,
  forall n a : Nat, N <= n ->
  forall step : Fin n -> Fin a -> Fin n,
    Synchronizing step ->
    ResetWithin step ((coefficient + epsilon) * (n : Real)^3)
\end{verbatim}
\end{quote}
Here \lean{coefficient} is $7/48$ in $\RR$;
\lean{Synchronizing} asserts an actual rank-one word, and
\lean{ResetWithin} asserts such a word with \lean{List.length} at most
the bound. Finite labelings identify this statement with \cref{thm:main}.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}%
>{\raggedright\arraybackslash}p{.51\linewidth}@{}}
\toprule
Mathematical component & Principal Lean modules \\
\midrule
Actual words, graphs, quotient capacity &
\lean{CernyWordKernel}, \lean{CernyKernel} \\
Whole-block and ordinary transport &
\lean{CernyWholeBlocks}, \lean{CernyDegreeTransport} \\
Connectors, plateau, simultaneous times &
\lean{CernyExistence}, \lean{CernyExistenceCalm} \\
All-subsets compression cap &
\lean{CernyCompression}, \lean{CernyCompressionCount},
\lean{CernyCompressionGlobal} \\
Classical constructions proved internally &
\lean{CernyPFVendor}, \lean{CernyPF},
\lean{CernyStableLinear}, \lean{CernyStableVectors},
\lean{CernyStableAvoid}, \lean{CernyStableUpgrade} \\
Actual prefix and mixed completion &
\lean{CernyPrefixGaps}, \lean{CernyGapAssembly},
\lean{CernyFiniteMixed}, \lean{CernyFiniteAssembly} \\
Scalar payment, errors, general inputs &
\lean{CernyScalar}, \lean{CernyError}, \lean{CernyReduction},
\lean{CernyUniform}, \lean{CernyComplete} \\
\bottomrule
\end{tabular}
\end{center}

The interface propositions \lean{PFUpgrade} and \lean{StableRankUpgrade}
are discharged by
\begin{center}
\lean{CernyPF.pfUpgrade_of_sync}\\
\lean{CernyStable.stableRankUpgrade_of_sync}.
\end{center}
The PF component incorporates Baobing Zhang's (\texttt{baobingzhang})
Apache-2.0 Lean formalization \cite{Zhang}, with source, attribution,
and license preserved in the artifact. Its bridge identifies the vendor
and original-word evaluators. The stable-rank component proves
avoid-or-compress by the linear-space argument and constructs the
splice $vzu$ explicitly.

\section{Reproducing the formal verification}
\label{app:formal-reproduction}

The complete formalization is preserved separately as
\texttt{completed-audit.zip}, with its certificate and reproduction guide.
It is not part of the files deposited on Hexagon. The artifact records
compilation of all 33 project modules
with \texttt{lean --trust=0}, module-by-module replay by
\texttt{leanchecker}, and a final
\texttt{leanchecker --verbose --fresh CernyComplete} replay.
The fresh replay checks imported logical declarations in a new environment;
it does not recompile every mathlib source. The certificate in
\texttt{project/verification.json} records the pinned tool and dependency
revisions, exact commands, and successful exit statuses. Detailed dependency
audits and execution logs are preserved in the artifact.

For readers with a copy of that artifact, extract it and, on
Linux x86\_64, run
\begin{quote}\small
\begin{verbatim}
cd cerny-7-48-completed-audit-2026-11-13/project
bash bootstrap_and_verify.sh --fresh-target
\end{verbatim}
\end{quote}
The bootstrap requires Python~3, \texttt{curl}, \texttt{git}, GNU
\texttt{tar} with zstd support, and network access to download fixed tool
and dependency versions. If that environment is already prepared, run
\texttt{python3 verify.py --fresh-target} instead.
The large Lean and mathlib installations are not embedded in the source
distribution.

These records belong to the supplied completed-audit artifact;
manuscript preparation did not repeat the full kernel replay.

\end{document}